\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\Ann}{Ann}

\newcommand{\len}{\ell}
\title{Sharp overlap bounds for doubled Artinian cuts}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{21 December 2026}
\begin{document}
\begin{abstract}
Let two cyclic cuts of a finite-length module be defined by the
squares of two parameters, with prescribed powers of the opposite
coordinates acting trivially. We bound their overlap by a piecewise
linear function of the two cut lengths. Explicit monomial examples
attain the bound, including unequal cuts with one length unbounded.
Each cut admits a square-zero half-length cover by an Artinian complete
intersection. Nevertheless the two covers have different annihilators
on the common reduced plane, where their lengths agree. Under the
additional square-zero cover hypothesis, a separate local argument
excludes equal odd block counts in codimension one.
\end{abstract}
\maketitle
\tableofcontents
\section{Setup}
Let $k$ be a field and $S=k[[x,y,u,v]]$. Write $\len$ for length over
$S$, equivalently dimension over $k$, and $M[f]$ for the kernel of
multiplication by $f$ on an $S$-module $M$. Suppose that $N$ has finite
length, that $B=N[v^2]$ and $C=N[u^2]$ are cyclic, and that
$y^mB=x^tC=0$ for positive integers $m,t$. Set
\[
 K=B\cap C,\quad z=\len K,\quad P=mt,\quad
 \len B=2b,\quad \len C=2a.
\]
We use the last normalization only when the lengths are even.
Write $s_B=\len B-z$ and $s_C=\len C-z$.

The point is to separate three conditions: a bound for the intersection
of two cuts, the existence of separate complete-intersection covers,
and compatibility of the covers in the given coordinates. We prove
the first two in a finite-length model and give an obstruction to
identifying the entire reduced covers. No simultaneous volume
presentation or arithmetic transport is assumed or constructed.
The argument uses layers for multiplication by a specified element,
rather than the maximal-ideal Hilbert function. For the latter in the
context of commuting nilpotents and Artinian algebras, see \cite{I}.
The comparison problem motivating the distinction between local tests
and simultaneous realizations is discussed in \cite{D}.

\section{The filtration bound}
For integers $h>0,z\ge0$, put
\[
 L_h(z)=\sum_{d\ge0}(z-dh)_+
       =(q+1)z-\frac{h q(q+1)}2,\qquad q=\lfloor z/h\rfloor.
\]
The following bound also works for single cuts and mixed powers.
\begin{theorem}
Let $i,j\in\{1,2\}$ and assume $E=N[v^i]$ and $F=N[u^j]$ are cyclic. Put
$z_{ij}=\len(E\cap F)$. If $z_{ij}>0$, put
\[
 h_E=\min_{f\in\Ann F}\len E/(u^j,f)E,\qquad
 h_F=\min_{g\in\Ann E}\len F/(v^i,g)F .
\]
Then $1\le h_E,h_F\le ijP$ and
\[
 \len E\ge L_{h_E}(z_{ij}),\qquad
 \len F\ge L_{h_F}(z_{ij}).
\]
In particular $\min(\len B,\len C)\ge L_{4P}(z)$.
\end{theorem}
\begin{proof}
The modules are subquotients of finite-length modules and the displayed
minima are attained. The upper bound for $h_E$ follows by taking
$f=x^t$: the cyclic module $E$ has a presentation over
$S/(v^i,y^m,u^j,x^t)$ after taking the indicated quotient. Positivity follows by
Nakayama's lemma: $\Ann F$ contains no unit.

Put $T=u^j$ and $E_d=T^dE/T^{d+1}E$. Multiplication by $T$
surjects $E_d$ onto $E_{d+1}$. Its kernel is represented by
elements of $T^dE\cap E[T]$: if $Ta=T^{d+2}b$, replace
$a$ by $a-T^{d+1}b$. Since $E[T]=E\cap F$, every
$f\in\Ann F$ kills this kernel. On $E_d$ the kernel and cokernel
of multiplication by $f$ have the same length, and the cokernel
is a quotient of $E/(T,f)E$ under multiplication by $T^d$.
Thus $\len E_d-\len E_{d+1}\le h_E$.
Rank--nullity gives $\len E_0=z_{ij}$. Summing
$\len E_d\ge(z_{ij}-dh_E)_+$ proves the first inequality;
the other is symmetric.
\end{proof}
\begin{corollary}
In the notation of Section~1, for even cut lengths,
\[
 z^2+4Pz\le16P\min(a,b),\qquad
 z^2\le4P\bigl(z+2\min(s_B,s_C)\bigr).
\]
Moreover $\len N\ge2a+2b-z$.
\end{corollary}
\begin{proof}
Writing $z=qh+r$, with $0\le r<h$, gives
\[
 L_h(z)=\frac{z^2}{2h}+\frac z2+\frac{r(h-r)}{2h}.
\]
Apply the theorem with $h=4P$. The second inequality is a
rearrangement of the first, and the last bound is $\len N\ge\len(B+C)$.
\end{proof}

Equality in the first filtration inequality is equivalent to
$\len E_d=(z_{ij}-dh_E)_+$ for every $d$. In particular, if
$z_{ij}=p h_E$, multiplication by $u^j$ has exactly $h_E$ Jordan
blocks of each size $1,\ldots,p$: the number of blocks of size
$d+1$ is $\len E_d-\len E_{d+1}$. This conclusion concerns the
single nilpotent operator; it does not identify the $S$-module.
\section{Sharpness with separate complete-intersection covers}
Fix $p\ge2$, $m,t\ge2$ and integers $e,e'\ge0$. Consider the cyclic
$S$-module
\[
 B_e=S/\bigl(y^m,v^2,x^{pt},
       x^{it}u^{2(p-i)+e}\ (0\le i<p)\bigr).
\]
Define $C_{e'}$ by interchanging $(x,u,t,e)$ with $(y,v,m,e')$.
In the $(x,u)$ monomial basis of $B_e$, strip $i$ consists of the
$x$ degrees from $it$ to $(i+1)t-1$ and the $2(p-i)+e$
allowed $u$ degrees. The last two $u$ levels in each strip are
exactly its contribution to $B_e[u^2]$. Their generators are
$x^{it}u^{2(p-i)+e-2}$. Multiplication by $x^t$ crosses to the
next strip, where those levels vanish. Consequently
\[
 B_e[u^2]\ \cong\ (S/(x^t,y^m,u^2,v^2))^p\
 \cong\ C_{e'}[v^2].
\]
Identify the indicated generators and form the module pushout.
Both cuts inject into it and have intersection the identified module.
Indeed on a sum of elements of the two cuts, $u^2$ vanishes precisely
when the $B_e$ component belongs to the identified kernel; the
argument for $v^2$ is the same. In particular these are the actual
kernels in the pushout, not merely two submodules annihilated by
the respective squares. The ends are free over their own
dual-number rings. There are also no singleton $u$-blocks in
the pushout: as a $k[u]$-module it is the direct sum of $B_e$
and a free $k[u]/(u^2)$-complement to $C_{e'}[v^2]$ in $C_{e'}$,
obtained by extending the strip basis over $k[u]/(u^2)$.
The argument for $v$ is symmetric.

Counting the strips gives
\[
 z=4Pp,\qquad b=Pp(p+1+e),\qquad a=Pp(p+1+e').
\]
If $e=0$, then $\len B_e=L_{4P}(z)$, and both quadratic bounds
are equalities. Varying $e'$ gives unequal cuts of arbitrarily
large length with the other cut and their intersection fixed.
For $e=e'=0$, both cuts attain the piecewise bound.

To cover $B_e$, take the complete intersection
\[
 \widetilde B_e=S/(y^m,v^2,x^{pt},u^{2(p+1+e)}).
\]
Its length is twice that of $B_e$. Its kernel to $B_e$ is square-zero:
if the two strip indices $i,j$ sum to at least $p$, the product
is divisible by $x^{pt}$; otherwise their combined $u$ exponent
is at least $2(p+1+e)$. The pairing extracting the top monomial
of the complete intersection is perfect. The kernel, being
square-zero and of half-length, equals its own annihilator,
and that pairing identifies it with the $k$-dual of the cut.
The same proof works modulo $v$ and for the reverse cover.

The two covers have the same lengths after imposing
$(v^i,u^j)$, namely $ijPp$ for $i,j\in\{1,2\}$.
On $u=v=0$ their annihilators in $k[[x,y]]$ are
$(x^{pt},y^m)$ and $(x^t,y^{pm})$. These are distinct for
$p\ge2$. In particular these entire reduced cover modules are
not isomorphic over the marked plane, despite their equal
lengths. This does not decide which comparison maps can exist
in a geometry that does not require identification of the
entire cover modules.

\section{A codimension-one obstruction}
\begin{proposition}
Suppose both cuts have length $2b$, with $b\ge7$ odd and
$3\not\mid b$. Assume $m,t\le4$, $m\mid 2b$, $t\mid 2b$,
and that the cuts are free over their respective dual-number
rings. Suppose further that $B/vB$ admits a cover with square-zero kernel
from $R[y]/y^m$ where $R$ is a binary Artinian complete
intersection on $x,u$, and the extension has length $2b$.
Then $\len K\le2b-2$. In particular at ambient length $15$
the equal case $b=7$ is impossible.
\end{proposition}
\begin{proof}
If $s_B\le1$ and $f$ kills $C$, the image $fB$ has length at
most one. From freeness over the $v$ dual numbers it has length
at least $2\len(f(B/vB))$: projection gives one copy, and
multiplication by $v$ gives another in its kernel. Thus $u^2$
and $x^t$ vanish on $B/vB$. The divisibility hypotheses force
$m,t\le2$, so the latter algebra is a quotient of
$k[[x,y,u]]/(x^t,y^m,u^2)$ of length at most eight.
Necessarily $b=7$ and $m=t=2$. The quotient kills precisely the
socle line spanned by $xyu$ in the length-eight rectangle.

Now $R$ has length seven. The square-zero kernel of the cover
contains $x^2,u^2,xyu$. Their products, using the independence
of the two $y$ layers, give $x^4=x^3u=x^2u^2=xu^3=u^4=0$ in
$R$. Thus its third radical power lies in its simple socle.
The maximal possible layer dimensions are $1,2,3,1$; length
seven forces equality in each degree. But an ideal with two
generators and no relations below degree three can kill at most
two of the four binary cubics modulo degree four, forcing the
third layer to have dimension at least two. This contradiction
proves the overlap estimate. At length fifteen two length-fourteen
submodules meet in length at least thirteen.
\end{proof}

\section*{Scope and provenance}
The sharp bound is an algebraic statement about two cut modules.
The last obstruction uses an additional hypothesis on a single
cover; neither result invokes the proposed length-fifteen bound
for the signed two-slot model. The difference between the
annihilators in Section~3 also explains why matching lengths
cannot be used in place of a marked comparison map.
This draft builds on the author's working notes. ChatGPT assisted
with drafting, proof review and a targeted prior-work screen.

\end{document}